\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{newtxtext}
\usepackage{mathtools,amssymb}
\usepackage[smallerops]{newtxmath}
\usepackage{microtype}
\usepackage[a4paper,hcentering,textwidth=155mm,textheight=236mm,headheight=14pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{xcolor,fancyhdr,etoolbox,colortbl}
\newif\ifPaperColor
\PaperColortrue
\ifPaperColor
  \definecolor{PaperNavy}{HTML}{153E73}
  \definecolor{PaperTeal}{HTML}{00726C}
  \definecolor{PaperMath}{HTML}{114F82}
  \definecolor{PaperLink}{HTML}{155BA5}
  \definecolor{PaperCite}{HTML}{974220}
  \definecolor{PaperRule}{HTML}{76ABA9}
  \definecolor{PaperWash}{HTML}{EFF6FA}
  \definecolor{PaperRow}{HTML}{E1F3F0}
\else
  \colorlet{PaperNavy}{black}
  \colorlet{PaperTeal}{black}
  \colorlet{PaperMath}{black}
  \colorlet{PaperLink}{black}
  \colorlet{PaperCite}{black}
  \colorlet{PaperRule}{black!55}
  \colorlet{PaperWash}{black!4}
  \colorlet{PaperRow}{black!8}
\fi
\usepackage[unicode,colorlinks=true,linkcolor=PaperLink,citecolor=PaperCite,
  urlcolor=PaperTeal,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\makeatletter
\patchcmd{\@settitle}{\uppercasenonmath\@title}{}{}{}
\patchcmd{\@settitle}{\bfseries}{\bfseries\color{PaperNavy}}{}{}
\patchcmd{\@maketitle}{\topskip42\p@}{\topskip20\p@}{}{}
\patchcmd{\@setauthors}{\@topsep30\p@}{\@topsep22\p@}{}{}
\patchcmd{\@setauthors}{\centering\footnotesize}
  {\centering\footnotesize\color{PaperTeal}}{}{}
\patchcmd{\abstract}{\scshape\abstractname}
  {\scshape\color{PaperTeal}\abstractname}{}{}
\patchcmd{\section}{\scshape\centering}
  {\scshape\centering\color{PaperNavy}}{}{}
\patchcmd{\subsection}{\normalfont\bfseries}
  {\normalfont\bfseries\color{PaperNavy}}{}{}
\apptocmd{\th@plain}{\thm@headfont{\bfseries\color{PaperTeal}}}{}{}
\apptocmd{\th@remark}{\thm@headfont{\itshape\color{PaperTeal}}}{}{}
\renewcommand{\@biblabel}[1]{\textcolor{PaperNavy}{[#1]}}
\newcommand{\PaperAbstract}{%
  \hbox{%
    \rlap{\hskip 2pc\smash{%
      \color{PaperWash}\vrule width\dimexpr\textwidth-4pc\relax
        height\dimexpr\ht\abstractbox+8pt\relax
        depth\dimexpr\dp\abstractbox+8pt\relax}}%
    \rlap{\hskip 2pc\smash{%
      \color{PaperTeal}\vrule width2pt
        height\dimexpr\ht\abstractbox+8pt\relax
        depth\dimexpr\dp\abstractbox+8pt\relax}}%
    \box\abstractbox}}
\patchcmd{\@setabstracta}{\box\abstractbox}{\PaperAbstract}{}{}
\makeatother
\hypersetup{pdftitle={Large central values of Dirichlet L-functions for characters of fixed order},
 pdfsubject={Real parts at the central point for primitive characters of semiprime conductor},
 pdfauthor={Zikang Dong},pdfkeywords={Dirichlet L-functions, fixed order, resonance, root numbers}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathrm N}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\eps}{\varepsilon}
\newcommand{\Real}{\operatorname{Re}}
\newcommand{\half}{\tfrac12}
\newcommand{\Primes}{\mathcal P}
\newcommand{\I}{\mathcal I}
\newcommand{\G}{\mathcal G}
\newcommand{\D}{\mathcal D}
\newcommand{\Ocal}{\mathcal O}

\newcommand{\fb}{\mathfrak b}
\newcommand{\fm}{\mathfrak m}
\newcommand{\ff}{\mathfrak f}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fq}{\mathfrak q}
\newcommand{\fr}{\mathfrak r}
\newcommand{\psym}[2]{\left(\frac{#1}{#2}\right)_{\!g}}
\newcommand{\ab}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\jd}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\ch}{\chi_{q,r}}

\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Tr}{\mathcal T}
\newcommand{\Freq}{\mathcal S}

\newcommand{\Ind}{\mathbf 1}

\newcommand{\snorm}[2]{\lVert #1\rVert_{\mathfrak S_{#2}}}
\newcommand{\ZFR}{\mathsf Z}

\allowdisplaybreaks[1]
\let\PaperHeadRule\headrule
\renewcommand{\headrule}{{\color{PaperRule}\PaperHeadRule}}
\fancypagestyle{firstpage}{\fancyhf{}\fancyfoot[C]{\color{PaperTeal}\footnotesize\bfseries\thepage}}
\title[Large central values of Dirichlet $L$-functions]
{\large Large central values of Dirichlet $L$-functions\\ for characters of fixed order}
\author[Z. Dong]{Zikang Dong}
\address{(Zikang Dong) School of Mathematical Sciences, Soochow University, Suzhou, China}
\email{zikangdong@gmail.com}
\date{}
\begin{document}
\begin{abstract}
For each fixed integer $g\ge2$ we study large positive real parts of
central Dirichlet $L$-values for primitive characters of exact order $g$.
The conductors are products of two distinct primes in
$(\sqrt x/2,\sqrt x)$. On the scale
$\sqrt{\log x\,\log_3x/\log_2x}$ for the logarithm of the real part,
a positive semidefinite kernel gives coefficient $1$ for quadratic
characters. For $g\ge3$, power reciprocity gives
$1/(2\sqrt{\varphi(g)})$ without any zero-free input.
We also prove that a common zero-free half-plane $\Real s>1-\delta$
for nonprincipal finite-order Hecke characters over $\Q(\zeta_g)$ gives
$\sqrt{\delta/2}$. Taking $\delta=1/8$ in light of Hu's preprint
gives a common coefficient $1/4$ for every fixed integer $g\ge3$,
including composite orders. The proof estimates
the fourth moment of the singular values of a root number matrix.
We also give lower bounds for the number of distinct conductors.
\end{abstract}
\maketitle
\thispagestyle{firstpage}
\section{Introduction}\label{sec:intro}

Let $g\ge2$ be fixed. We study the size of $\Real L(1/2,\chi)$ as $\chi$
ranges over primitive Dirichlet characters of order $g$.
A useful way to enforce the order is to choose a character $\psi_q$ of
order $g$ at each of several primes $q$ and to form
$\psi_q\overline{\psi_r}$ for distinct $q,r$. The resulting family has a
second feature. If the diagonal is temporarily included, the sum of
the character values at any integer $n$ is a squared modulus.
Lamzouri \cite{Lam} used this observation to obtain large values at
fixed real points $1/2<\sigma\le1$. At $\sigma=1/2$ the cost of removing
the diagonal is the main obstruction to using the same truncation.

Put $X=\sqrt{x}$ and write
\[
 \Primes=\Primes_g(X)=
 \{q\text{ prime}: X/2<q<X,\ q\equiv1\pmod{2g}\},
 \qquad
 \Phi(x)=\sqrt{\frac{\log x\,\log_3 x}{\log_2 x}} .
\]
Here $\log_j$ denotes the $j$-fold iterated natural logarithm. Define
\begin{equation}\label{eq:const}
 b_g=\begin{cases}
        1/4& (g=2),\\
        1/(8\varphi(g))& (g\ge3),
       \end{cases}
 \qquad
 \kappa_g=\begin{cases}2&(g=2),\\ \sqrt 2&(g\ge3),\end{cases}
 \qquad c_g=\kappa_g\sqrt{b_g}.
\end{equation}
For real $c>0$, let $\mathcal N_g(x;c)$ count the distinct integers
$Q=qr$ with $q,r\in\Primes$, $q<r$, such that some primitive even
character $\chi$ of conductor $Q$ and order $g$ satisfies
$\Real L(1/2,\chi)\ge \exp(c\Phi(x))$.

Our first result uses no zero-free hypothesis.
\begin{theorem}\label{thm:main}
For each fixed integer $g\ge2$ and every fixed $0<c<c_g$,
\begin{equation}\label{eq:count}
 \begingroup\color{PaperMath}
 \liminf_{x\to\infty}\frac{\log\mathcal N_g(x;c)}{\log x}
       \ \ge\ \frac34-\frac{c^2}{\kappa_g^2}.
 \endgroup
\end{equation}
In particular, there are at least $x^{3/4-b_g-o(1)}$ distinct conductors
$Q$ of the indicated form for which
\begin{equation}\label{eq:central}
 \begingroup\color{PaperMath}
 \Real L(\tfrac12,\chi)\ge
 \exp\!\left((c_g+o(1))\Phi(x)\right),
 \qquad
 c_g=\begin{cases}
       1 &(g=2),\\
       1/(2\sqrt{\varphi(g)}) &(g\ge3).
     \end{cases}
 \endgroup
\end{equation}
The error terms in this assertion can be chosen independently of the
conductors counted, with $g$ fixed.
\end{theorem}

Every such conductor lies in $(x/4,x)$. For $g=2$, it is a positive
fundamental discriminant $D=qr$ with both prime factors congruent to
$1$ modulo $4$. We denote the Kronecker symbol by $\chi_D$.
\begin{corollary}\label{cor:quad}
For at least $x^{1/2-o(1)}$ distinct positive fundamental discriminants
$D=qr$ as above,
\[
 \begingroup\color{PaperMath}
 L(\tfrac12,\chi_D)\ge
 \exp\!\left((1+o(1))\sqrt{\frac{\log x\,\log_3x}{\log_2x}}\right).
 \endgroup
\]
\end{corollary}
For $g=3,4,6$, the constant in \eqref{eq:central} is $1/(2\sqrt2)$
and the corresponding exponent in the conductor count is $11/16$.

\subsection{A coefficient independent of the order}
For $g\ge3$, put $K=\Q(\zeta_g)$, where $\zeta_g$ is a primitive
$g$th root of unity. For $0<\delta\le1/2$, let $\ZFR_K(\delta)$
denote the assertion that every nonprincipal primitive finite-order
Hecke $L$-function over $K$ is zero-free in $\Real s>1-\delta$.

\begin{theorem}\label{thm:transfer}
Let $g\ge3$ be fixed and suppose $\ZFR_K(\delta)$ holds.
For every fixed $0<c<\sqrt{\delta/2}$,
\begin{equation}\label{eq:transfer}
 \begingroup\color{PaperMath}
 \liminf_{x\to\infty}
    \frac{\log\mathcal N_g(x;c)}{\log x}\ge\frac34-\frac{c^2}{2}.
 \endgroup
\end{equation}
If $\delta=1/2$ and the Riemann hypothesis holds for primitive
Dirichlet $L$-functions, then for $0<c<1/2$ and $0<\eta<1-4c^2$
there exists $C=C(g,c,\eta)>0$ such that
\begin{equation}\label{eq:many}
 \begingroup\color{PaperMath}
 \mathcal N_g(x;c)\ge x\exp\!\left(
 -C\frac{\log x}{(\log_2 x)^\eta\log_3 x}\right)
 \endgroup
\end{equation}
for all sufficiently large $x$.
\end{theorem}

\begin{corollary}[Using Hu's Theorem~1.2]\label{cor:uniform}
For each fixed integer $g\ge3$ and all sufficiently large $x$,
there is a primitive even character $\chi$ of order $g$ and
conductor $qr$, with $q,r\in\Primes$ and $q<r$, satisfying
\begin{equation}\label{eq:uniform}
 \begingroup\color{PaperMath}
 \Real L(\half,\chi)\ge \exp\!\left((C_g-o(1))\Phi(x)\right),\qquad
 C_g=\max\left\{\frac1{2\sqrt{\varphi(g)}},\frac14\right\}.
 \endgroup
\end{equation}
For every fixed $0<c<C_g$, the count \eqref{eq:transfer} holds.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:transfer} with $\delta=1/8$ by
Hu \cite[Theorem~1.2]{Hu}. A nonprincipal finite-order character
cannot be a unitary power of the norm, so the exceptional case of
that theorem does not occur. Combine this with Theorem~\ref{thm:main}
and let $c$ tend to $C_g$ from below as in Section~\ref{sec:proof}.
\end{proof}

For $g=3$ we retain $1/(2\sqrt2)$. The two bounds coincide for
$g=5$, and $1/4$ improves the first for primes $g\ge7$. Throughout,
$g$ is fixed before $x$ tends to infinity. The threshold for $x$
may depend on $g$.

Theorem~\ref{thm:transfer} gives the following bounds for fixed $c$
strictly below the indicated endpoints.
\smallskip
\begin{center}
\renewcommand{\arraystretch}{1.22}
\arrayrulecolor{PaperNavy}
\begin{tabular}{lccc}
\hline
\rowcolor{PaperNavy}
\color{white}Zero-free result & \color{white}$1-\delta$ &
\color{white}endpoint for $c$ & \color{white}count\\
\hline
Cureton--Thorner \cite[Cor.~1.2]{CT} & $31/32$ & $1/8$ & \eqref{eq:transfer}\\
\rowcolor{PaperRow}
Hu \cite[Thm.~1.2]{Hu} & $7/8$ & \textcolor{PaperTeal}{\boldmath$1/4$} & \eqref{eq:transfer}\\
Dedekind ERH \cite[Cor.~1.2]{ERH} & $1/2$ & $1/2$ & \eqref{eq:many}\\
\hline
\end{tabular}
\arrayrulecolor{black}
\end{center}
\smallskip
The three rows use separate preprint results. The first two
supply the indicated half-planes for every number field. The last
uses \cite[Corollary~1.2]{ERH} both over $K$ and over $\Q$.
It concerns the open critical strip. Nonvanishing on $\Real s=1$
is classical, and the Euler product covers $\Real s>1$.
Equivalently, one may use \cite[Theorem~1.1]{ERH} for the cyclic
class field cut out by a character. Its zeta function factors into
the Hecke $L$-functions of the powers of that character, each with
its own primitive conductor \cite[Ch.~VII, (10.4)--(10.6)]{Neu}.
All factors are holomorphic in the open strip. The checks in
\cite{Checks} concern the external ERH statements alone.
Theorem~\ref{thm:main} is independent of all three inputs.

\subsection{Related results}
Soundararajan \cite[Theorem~2, arXiv version]{Sound} proved that some
fundamental discriminant $D$ with $x\le |D|\le 2x$ satisfies
\[
 L(\tfrac12,\chi_D)\ge
 \exp\!\left(\left(\frac1{\sqrt5}+o(1)\right)
                         \sqrt{\frac{\log x}{\log_2 x}}\right).
\]
Fan, Hua and Xie \cite[Theorem~1.1]{FHX} obtained the same scale
with coefficient $\sqrt{8/45}$ for primes $x<p\le2x$ satisfying
$p\equiv1\pmod8$. For fundamental discriminants $x<|D|\le2x$,
Darbar and Maiti \cite[Theorem~1]{DM} proved a lower bound for
$\max |L(1/2,\chi_D)|$ on the scale $\Phi(x)$ with coefficient
$1/2$ under the generalized Riemann hypothesis (GRH). Dong, Wang,
Zhang and Zhao \cite[Theorem~1.1]{DWZZ} state the corresponding
bound with coefficient $1$ under GRH. Our proof of
Corollary~\ref{cor:quad} is independent of these estimates and gives
positive values with two prime factors of comparable size.

For even $g>2$, an unconditional result on a different family follows
from Gun and Lunia \cite[Theorem~1]{GL}. Indeed, fix a prime
$q_0\equiv1\pmod{2g}$ and a character $\psi$ of order $g$ modulo $q_0$.
Then $\psi$ is nonquadratic and $\psi^2$ is nonprincipal, hence
primitive modulo the prime $q_0$. Take the single summand $F=\psi$
in their theorem. For the fundamental discriminants $8d$ there,
$(d,2q_0)=1$, so $\psi\chi_{8d}$ has conductor $8|d|q_0$
and order $\operatorname{lcm}(g,2)=g$. This gives large absolute
values with logarithm of order at least $\sqrt{\log x/\log_2x}$
and a fixed local character at $q_0$. For order three, Baier and
Young \cite[Theorem~1.1]{BY} proved an asymptotic formula for the
smoothed first moment over primitive cubic characters of conductor
coprime to $3$.

The use of two prime factors in our family goes back to Lamzouri's
work at $1$ \cite[Lemma~2.2]{Lam17}. In \cite[\S2, Lemmas~2.1--2.2]{Lam} the
local characters at two primes agree at every prime up to a cutoff.
This makes the initial Euler factors large, while the square obtained
on restoring the diagonal controls the rest of the Dirichlet polynomial.
For a truncation of length $x^{1/(2\sigma)+o(1)}$, the exponent available
to pay for the local restrictions is
\[
 \frac12-\frac{1-\sigma}{2\sigma}=1-\frac{1}{2\sigma}.
\]
It vanishes at the centre. We change both the local restrictions and
the representation of the central value.

\subsection{Method}
Let $\psi_q$ be an even character of order $g$ modulo $q\in\Primes$.
For the moment the choice of $\psi_q$ is immaterial. For any $n\ge1$,
\begin{equation}\label{eq:square}
 \sum_{q,r\in\Primes}\psi_q(n)\overline{\psi_r(n)}
     =\left|\sum_{q\in\Primes}\psi_q(n)\right|^2.
\end{equation}
A weight with nonnegative Fourier coefficients in the local character
values preserves this positivity. We construct such a weight $W$ with
two additional properties. Its maximum is at most $x^\beta$, and
multiplication by the real part of a squarefree Euler polynomial increases
every Fourier coefficient by at least a common factor $\lambda$. For
$\eta=0$ in Section~\ref{sec:entropy} and fixed $c<\kappa_g\sqrt{\beta}$, our construction gives
$\log\lambda\ge c\Phi(x)$ for all sufficiently large $x$. This comparison
requires no equidistribution of the local character values.

Our prime weights follow the choice of Bondarenko and Seip
\cite[Section~2]{BS}. A product probability measure selects a set of
frequencies according to their probabilities. The entropy of a distribution
and the overlap of its square root with a translate play related
roles in the work of Dong, Yang, Zhao and Zhou
\cite[Section~1.4]{DYZZ}. Here we take a leading eigenvector of a
convolution matrix restricted to the selected set. Extending this vector
by zero gives a coefficientwise inequality. A related use of a restricted
eigenfunction on the binary cube occurs in Navon and Samorodnitsky
\cite[\S2.2, proof of Proposition~1.3]{NS}. We apply the inequality to the real part of the
entire Euler polynomial, which retains the phases needed for $g>2$.

To explain the admissible range of $\beta$, suppose the first sum of
the approximate functional equation has length about $x^{1-\theta}$.
The normalized diagonal costs at most $x^{\beta-\theta/2+o(1)}$.
When $g=2$, the two sums coincide at the balanced length. Their weights
depend on $qr$. A Gaussian factor in $\log q-\log r$ gives a Gram
representation for each summand, so we can take $\theta=1/2$.

For Theorem~\ref{thm:main} with $g\ge3$, we choose $\theta=1/(4\varphi(g))$. We show that the root
numbers, summed against arbitrary bounded row and column coefficients,
give a saving of $x^{\theta-o(1)}$ over the trivial bound. Expanding the
Fourier weight costs at most $x^\beta$ and summing the shorter polynomial
costs $x^{\theta/2+o(1)}$. Thus the two errors permit the same range
$\beta<\theta/2=b_g$. The saving comes from one missing prime ideal in
the conductor of a Hecke character attached to each row of the root
number matrix.

For Theorem~\ref{thm:transfer} we take $\theta=\delta/2$.
We pair the root number matrix with the entire weighted short sum.
A fourth moment of singular values and a mean square for this short
sum allow $\beta<\delta/4$. The mean square involves Kummer characters.
For odd $g$ every nonzero frequency gives a nonprincipal
character. For even $g$ there may also be nonzero exceptional
frequencies. Lemma~\ref{lem:exceptional} identifies them and bounds
their number independently of $x$.

\subsection{Conventions}
We write $\mu_g$ for the complex $g$th roots of unity. A sum over $q,r$
without a range runs over ordered pairs in $\Primes^2$. A character at an
integer not coprime to its modulus has value zero. The notation $\int_{(a)}$
denotes an upward integral on $\Real s=a$. Unless indicated otherwise,
constants may depend on $g$ and on the fixed parameters introduced in
the argument. We use $\eps$ for an arbitrarily small positive constant,
whose value may change between occurrences. Where we give both a journal reference and an
arXiv version, theorem and equation numbers refer to the indicated
arXiv version unless stated otherwise.

\section{A weighted inequality on a finite group}\label{sec:weights}

For a finite set of primes $\I$, put
\[
 \G=(\Z/g\Z)^{\I},\qquad \widehat\G=\mu_g^\I,\qquad
 z^v=\prod_{p\in\I}z_p^{v_p}\quad (v\in\G,\ z\in\widehat\G).
\]
We use counting measure on $\G$ and probability Haar measure on
$\widehat\G$. Thus $A(z)=\sum_{v\in\G}\widehat A(v)z^v$ and
$\widehat{AB}=\widehat A*\widehat B$, where
$(f*h)(v)=\sum_{w\in\G}f(v-w)h(w)$. Our test function is
\begin{equation}\label{eq:F}
 F(z)=\Real\prod_{p\in\I}(1+z_p/\sqrt p).
\end{equation}
Write $k=\widehat F$. The coefficients of the product before taking
real parts are nonnegative. Taking real parts averages the coefficients
at $v$ and $-v$, so $k(v)=k(-v)\ge0$. The matrix
$\mathcal K=(k(v-w))_{v,w\in\G}$ is real and symmetric.

\begin{lemma}\label{lem:perron}
Let $\Freq$ be a nonempty subset of $\G$ and let $\lambda$ be the
largest eigenvalue of $\mathcal K_{\Freq,\Freq}$. There is a real-valued
function $W$ on $\widehat\G$ satisfying
\begin{gather}
 0\le W(z)\le W(1)\le|\Freq|,\qquad
 \widehat W(0)=1,\qquad \widehat W(v)\ge0,\label{eq:W}\\
 \widehat{FW}(v)\ge\lambda\widehat W(v)\quad (v\in\G).
 \label{eq:comparison}
\end{gather}
In particular, $\sum_v|\widehat W(v)|=W(1)$.
\end{lemma}

\begin{proof}
Choose a real unit eigenvector $a$ for $\lambda$ on $\Freq$.
Replacing its entries by their absolute values cannot decrease the
Rayleigh quotient, so we may take $a\ge0$. Extend $a$ by zero to $\G$.
Then $k*a=\lambda a$ on $\Freq$ and $k*a\ge0=\lambda a$ elsewhere.
With $\widetilde a(v)=a(-v)$, let
\[
 W(z)=\left|\sum_v a(v)z^v\right|^2,\qquad
 \widehat W=a*\widetilde a.
\]
Convolving $k*a\ge\lambda a$ with $\widetilde a$ proves
\eqref{eq:comparison}. The constant coefficient is $\sum_v a(v)^2=1$,
and $W(1)=(\sum_v a(v))^2\le|\Freq|$ by Cauchy--Schwarz.
The other assertions follow from $a\ge0$.
\end{proof}

The support bound in the lemma applies to $a$. What we need for
$\widehat W$ is the bound on its $\ell^1$ norm. Its support may contain
many more than $|\Freq|$ elements.

\begin{lemma}\label{lem:gram}
Let $B=(B_{ij})$ be a real symmetric positive semidefinite matrix on a
finite index set, and let $z_i\in\widehat\G$. Put $W_{ij}=W(z_i\overline{z_j})$.
For arbitrary complex numbers $u_i$ we have
\begin{equation}\label{eq:gram}
 \sum_{i,j}B_{ij}W_{ij}u_i\overline{u_j}
    \ge \sum_{i,j} B_{ij}u_i\overline{u_j}\ge0.
\end{equation}
Also,
\begin{equation}\label{eq:boost}
 \begingroup\color{PaperMath}
 \sum_{i,j}B_{ij}W_{ij}F(z_i\overline{z_j})
      \ge\lambda\sum_{i,j} B_{ij}W_{ij}.
 \endgroup
\end{equation}
\end{lemma}

\begin{proof}
If $\widehat A\ge0$, expanding $A(z_i\overline{z_j})$ gives
\[
 \sum_{i,j} B_{ij}A(z_i\overline{z_j})u_i\overline{u_j}
 =\sum_v\widehat A(v)\sum_{i,j}B_{ij}
      (z_i^v u_i)\overline{(z_j^v u_j)}\ge0 .
\]
Apply this with $A=W-1$, and then with $A=(F-\lambda)W$ and $u_i=1$.
\end{proof}

\begin{remark}
For $g=2$ identify $v$ with the squarefree integer
$m_v=\prod_{p:v_p=1}p$. Then
\[
 k(v-w)=\sqrt{\frac{\gcd(m_v,m_w)}{\operatorname{lcm}(m_v,m_w)}}.
\]
This is the kernel of the G\'al sum in \cite[eq.~(1.1)]{BT} at
$\alpha=1/2$, restricted to squarefree integers as in
\cite[eqs.~(1.2) and (1.5)]{BT}. For $g>2$, replacing \eqref{eq:F} by a product
of real parts would introduce mixed conjugations that do not occur
in the Dirichlet polynomial. The symmetry $k(v)=k(-v)$ is sufficient.
\end{remark}

\section{The choice of frequencies}\label{sec:entropy}
Write $L=\log x$, $\ell=\log L$ and $m=\log\ell$. For a fixed
$0\le\eta<1$ put
\[
 J_\eta=\ell^\eta,\qquad D_\eta=\frac{L}{mJ_\eta}.
\]
Then $L/\ell=o(D_\eta)$ and $D_\eta=o(L)$. We take $\eta=0$
except when proving \eqref{eq:many}. Restricting the number of
nonzero coordinates of each frequency will control the fourth
moment of the weight.

\begin{proposition}\label{prop:weight}
Fix $0<\alpha<\beta$. For all sufficiently large $x$, one can choose
a set of primes $\I$ with $\max\I\le L^{1+o(1)}$ and a nonempty
$\Freq\subset\G$ such that $|\Freq|\le x^\beta$ and
\begin{equation}\label{eq:gain}
 \begingroup\color{PaperMath}
 \log\lambda\ge\bigl(\kappa_g\sqrt{\alpha(1-\eta)}+o(1)\bigr)\Phi(x).
 \endgroup
\end{equation}
The weight of Lemma~\ref{lem:perron} then satisfies
$\E W^4\le\exp(O_g(D_\eta))$ under probability Haar measure,
with the implied constant also depending on the fixed parameters.
\end{proposition}

\subsection{Prime sums}
Set $A=\alpha/(1-\eta)$ and $j_p=\log(p/(L\ell))$. Choose
\begin{equation}\label{eq:profile}
 \I=\{p:J_\eta\le j_p\le\ell/m\},\qquad
 u_p=\frac{A L\ell}{m p j_p^2}
     =\frac{A\ee^{-j_p}}{m j_p^2}\quad (p\in\I).
\end{equation}
Thus $\max u_p=o(1)$ and every $p\in\I$ is at most
$Y=L\ell\exp(\ell/m)=L^{1+o(1)}$. The prime number theorem gives
\begin{align}
 \sum_{p\in\I}\frac1{p j_p}
 &\sim\int_{J_\eta}^{\ell/m}\frac{\dd t}{t(\ell+m+t)}
 \sim (1-\eta)\frac m\ell,\label{eq:sum1}\\
 \sum_{p\in\I}\frac{1+\log j_p}{p j_p^2}
 &\ll\frac{1+\log J_\eta}{\ell J_\eta},\qquad
 \sum_{p\in\I}\frac1{p j_p^2}\ll\frac1{\ell J_\eta}.
 \label{eq:sum2}
\end{align}
Indeed, partial summation with the decreasing weight
$1/(y\log(y/(L\ell)))$ and the substitution $y=L\ell\ee^t$
give the first integral. Use $\ell+m+t\sim\ell$ uniformly and
$\log(\ell/(mJ_\eta))=(1-\eta)m-\log m$.
For \eqref{eq:sum2}, the sum of $1/p$ over $k\le j_p<k+1$
is $O(1/\ell)$ for each integer $k\ge1$. Summing over
$k\ge\lfloor J_\eta\rfloor$ gives the bounds.

\subsection{Entropy and translation}
Let $s_g$ be the number of distinct elements in $\{1,-1\}$ modulo $g$,
so $\kappa_g=2/\sqrt{s_g}$. Define a probability distribution $P_p$
on $\Z/g\Z$ by assigning mass $1-u_p$ to $0$, and mass $u_p/s_g$
to each of the $s_g$ elements of $\{1,-1\}$. The other masses vanish.
With the convention $0\log 0=0$, put
\[
 H_p=-\sum_j P_p(j)\log P_p(j),\qquad
 d_p=\sum_j\sqrt{P_p(j)P_p(j+1)} .
\]
All indices in these sums are cyclic. Direct calculation gives
\begin{align*}
 H_p&=u_p\log(1/u_p)+O(u_p),\\
 d_p&=2\sqrt{(1-u_p)u_p/s_g}+\Ind_{\{g=3\}}u_p/2
       =(\kappa_g+o(1))\sqrt{u_p}.
\end{align*}
The extra term when $g=3$ comes from the two nonzero residues being
adjacent. For $g=2$ the two directed edges between $0$ and $1$ give
the two equal terms in $d_p$.

Since $\log(1/u_p)=j_p+2\log j_p+\log(m/A)$, equations
\eqref{eq:sum1} and \eqref{eq:sum2} give
\begin{align}
 H:=\sum_{p\in\I}H_p&=(\alpha+o(1))L,\qquad
 \sum_{p\in\I}u_p\ll D_\eta,\label{eq:H}\\
 \sum_{p\in\I}\frac{d_p}{\sqrt p}
 &=(\kappa_g+o(1))\sqrt{\frac{A L\ell}{m}}
             \sum_{p\in\I}\frac1{p j_p}
   =\bigl(\kappa_g\sqrt{\alpha(1-\eta)}+o(1)\bigr)\Phi(x).
    \label{eq:overlap}
\end{align}
In the entropy sum the main term is $\sum_p u_p j_p\sim\alpha L$.
The remaining terms are $O_A(D_\eta(1+\log J_\eta+\log m))=o(L)$.

\subsection{Restriction of the product vector}
Let $\nu=\bigotimes_{p\in\I}P_p$ on $\G$, and let $s(v)$ count the
nonzero coordinates of $v$. For a sufficiently large constant $C_0$ put
\[
 \Freq=\{v:\nu(v)>0,\ -\log\nu(v)\le\beta L,\ s(v)\le C_0D_\eta\}.
\]
Each point in $\Freq$ has mass at least $x^{-\beta}$, so
$|\Freq|\le x^\beta$. We claim that for some $c_0>0$,
\begin{equation}\label{eq:concent}
 \nu(\G\setminus\Freq)\le \exp(-c_0 L/\ell).
\end{equation}
Under $\nu$, the variables $Z_p=-\log P_p(v_p)$ are independent
and lie in $[0,M_0]$ almost surely, with $M_0=2\ell$ for all large $x$
by \eqref{eq:profile}. Their means sum to $H$. For any fixed $t>0$,
convexity on $[0,1]$ gives
\[
 \E\exp(t Z_p/M_0)
 \le 1+(\ee^t-1)\E Z_p/M_0
 \le \exp\bigl((\ee^t-1)\E Z_p/M_0\bigr).
\]
Thus $\Pr_\nu(-\log\nu(v)>\beta L)$ is at most
$\exp(((\ee^t-1)H-t\beta L)/M_0)$. Choose $t$ small enough that
$(\ee^t-1)\alpha<t\beta$ and apply \eqref{eq:H}.
For the second restriction use
\[
 \E_\nu\ee^{s(v)}=\prod_p(1+(\ee-1)u_p)
 \le\exp\left((\ee-1)\sum_p u_p\right).
\]
By Markov's inequality $\Pr_\nu(s(v)>C_0D_\eta)\le\exp(-D_\eta)$
for $C_0$ large enough. Since $L/\ell=o(D_\eta)$, the two bounds
prove \eqref{eq:concent} and show that $\Freq$ is nonempty.

\begin{proof}[Proof of Proposition~\ref{prop:weight}]
Let $f(v)=\sqrt{\nu(v)}$ and $f_0=f\Ind_\Freq$. We have
$\norm{f}_2=1$ and $\norm{f-f_0}_2^2=\nu(\G\setminus\Freq)$.
The operator $\mathcal K$ from Section~\ref{sec:weights} satisfies
\[
 \norm{\mathcal K}_{2\to2}\le\sum_v k(v)=F(1)
 \le\exp\left(\sum_{p\le Y}p^{-1/2}\right)
 \le\exp\bigl(L^{1/2+o(1)}\bigr).
\]
Consequently
\[
 \ab{\langle f,\mathcal K f\rangle-\langle f_0,\mathcal K f_0\rangle}
 \le 2\norm{\mathcal K}_{2\to2}\norm{f-f_0}_2
 \le 2\exp\!\left(O(\sqrt{Y})-\frac{c_0 L}{2\ell}\right)=o(1).
\]
The Rayleigh quotient of $f_0$ is at least $\langle f_0,\mathcal K f_0\rangle$,
since the latter is nonnegative and $\norm{f_0}_2\le1$.

For a vector $v$ with coordinates $0$ and $1$, the tensor product gives
\[
 \sum_w f(w)f(w+v)=\prod_{p:v_p=1}d_p.
\]
The same inner product is obtained with $-v$ in place of $v$.
Thus averaging the two coefficients at $v$ and $-v$ when taking the
real part in \eqref{eq:F} costs no factor of two. Expansion gives
\begin{equation}\label{eq:prod}
 \lambda\ge\langle f,\mathcal K f\rangle-o(1)
     =\prod_{p\in\I}\left(1+\frac{d_p}{\sqrt p}\right)-o(1).
\end{equation}
The error on replacing the logarithm of the product by
$\sum_p d_p/\sqrt p$ is $O(\sum_{p\le Y}1/p)=o(\Phi(x))$.
This and \eqref{eq:overlap} prove \eqref{eq:gain}.

Finally, for some constant $B_g\ge1$,
\begin{equation}\label{eq:hc}
 \left\|\sum_v a(v)z^v\right\|_8^2
       \le\sum_v B_g^{s(v)}|a(v)|^2.
\end{equation}
To see this in one coordinate write the polynomial as $a+h$ with
$\E h=0$, $b=\|h\|_2$ and $\|h\|_\infty\le\sqrt g\,b$.
Expand $|a+h|^8$. The first-degree terms vanish in expectation.
The terms of degree $j\ge2$ in $h,\bar h$ contribute in absolute
value at most $\binom8j |a|^{8-j}g^{(j-2)/2}b^j$. Bounding odd powers
by adjacent even powers gives $\E|a+h|^8\le(|a|^2+B_g b^2)^4$
for large enough $B_g$. For the induction step write the
polynomial as $P(z',z_p)=\sum_{j\bmod g}P_j(z')z_p^j$. Apply the
one-coordinate inequality for fixed $z'$, then the triangle inequality
in $L^4(\dd z')$ and Parseval in the last coordinate. This gives
\[
 \|P\|_8^2\le\left\||P_0|^2+B_g\sum_{j\ne0}|P_j|^2\right\|_4
 \le\|P_0\|_8^2+B_g\sum_{j\ne0}\|P_j\|_8^2 .
\]
Induction proves \eqref{eq:hc}. For the unit eigenvector in
Lemma~\ref{lem:perron}, the right side of \eqref{eq:hc} is at most
$B_g^{C_0D_\eta}$ by the support restriction. Hence
$\E W^4=\|P\|_8^8\le B_g^{4C_0D_\eta}$, as required.
\end{proof}

\section{Smoothing at the central point}\label{sec:afe}

For a primitive even Dirichlet character $\chi$ of conductor $Q>1$,
write
\[
 \tau(\chi)=\sum_{a\bmod Q}\chi(a)\ee^{2\pi i a/Q},
 \qquad \omega(\chi)=\frac{\tau(\chi)}{\sqrt Q}.
\]
The completed function $\Lambda(s,\chi)=(Q/\pi)^{s/2}\Gamma(s/2)L(s,\chi)$
is entire and satisfies
$\Lambda(s,\chi)=\omega(\chi)\Lambda(1-s,\overline\chi)$.
This is the even case of the Dirichlet functional equation with
the positive additive phase in
\href{https://dlmf.nist.gov/25.15#E5}{DLMF (25.15.5)--(25.15.6)},
after the reflection and duplication formulas for $\Gamma$.
In particular $|\omega(\chi)|=1$. Set
\[
 \gamma(s)=\pi^{-s/2}\frac{\Gamma(1/4+s/2)}{\Gamma(1/4)},
 \qquad
 V(y)=\frac{1}{2\pi i}\int_{(2)}
       \gamma(s)\ee^{s^2}y^{-s}\frac{\dd s}{s}\qquad(y>0).
\]

\begin{lemma}\label{lem:afe}
For any $N>0$,
\begin{equation}\label{eq:afe}
 \begingroup\color{PaperMath}
 L(\half,\chi)=
 \sum_{n\ge1}\frac{\chi(n)}{\sqrt n}V(n/N)
 +\omega(\chi)\sum_{n\ge1}\frac{\overline{\chi(n)}}{\sqrt n}V(nN/Q).
 \endgroup
\end{equation}
For every fixed $A>0$ and all $y>0$,
\begin{equation}\label{eq:Vest}
 0\le V(y)\le 1,\qquad |1-V(y)|\ll y^{1/4},
 \qquad V(y)\ll_A (1+y)^{-A}.
\end{equation}
In particular,
\begin{equation}\label{eq:Vsum}
 \sum_{n\ge1}n^{-1/2}V(n/Z)\ll\sqrt Z\quad(Z\ge1),
 \qquad |L(\half,\chi)|\ll Q^{1/4}.
\end{equation}
\end{lemma}

\begin{proof}
The first sum on the right of \eqref{eq:afe} equals
\[
 \frac{1}{2\pi i}\int_{(2)}
    \gamma(s)L(\half+s,\chi)\ee^{s^2}N^s\frac{\dd s}{s}.
\]
Shift to $\Real s=-2$. The only possible pole is at $s=0$, with residue
$L(1/2,\chi)$, since the gamma factor and the $L$-function occur together.
If the central value vanishes, this singularity is removable.
The functional equation gives
\[
 \gamma(s)L(\half+s,\chi)
   =\omega(\chi)Q^{-s}\gamma(-s)L(\half-s,\overline\chi).
\]
Changing $s$ to $-s$ in the integral on the new line gives the
negative of the second sum in \eqref{eq:afe}. On horizontal segments
at height $\pm T$ in this strip, $\ee^{s^2}=O(\ee^{-T^2})$.
To bound the remaining factors for fixed $Q,N$, put $w=1/2+s$.
Use \cite[Lemma~2.1]{Zam} over $\Q$ with parameter $1/4$ for
$-1/4\le\Real w\le5/4$. Use absolute convergence to the right,
and the functional equation to the left. Stirling's formula now
gives at most polynomial growth on the horizontal segments.

For the sign of $V$ we record a formula that will also be used below.
Let
\[
 A_0(u)=\frac{1}{\Gamma(1/4)}
           \int_{\pi \ee^{2u}}^\infty v^{1/4}\ee^{-v}\frac{\dd v}{v},
 \qquad G(t)=\frac{\ee^{-t^2/4}}{\sqrt{4\pi}} .
\]
For $\Real s>0$, reversing the order of integration gives
\[
 \int_{\R} A_0(u)\ee^{su}\dd u=\frac{\gamma(s)}s,\qquad
 \int_{\R} G(t)\ee^{st}\dd t=\ee^{s^2}.
\]
On the line $\Real s=2$ both exponentially weighted functions are
integrable, and the product of their transforms is integrable in
$\operatorname{Im}s$. Fourier inversion of the convolution gives
\begin{equation}\label{eq:convol}
 V(\ee^t)=\int_{\R}A_0(u)G(t-u)\dd u.
\end{equation}
Since $0\le A_0\le1$ and $G$ is a probability density, the first
bound in \eqref{eq:Vest} follows. Moving the defining contour of $V$
to $\Real s=-1/4$ gives $V(y)=1+O(y^{1/4})$ for $y\le1$.
The bound for $|1-V(y)|$ then holds also for $y\ge1$. Moving the
contour to the right gives arbitrary power decay. Splitting at $n=Z$
proves the first estimate of \eqref{eq:Vsum}. For the second use
\eqref{eq:afe} with $N=\sqrt Q$.
\end{proof}

For primitive even quadratic characters the choice $N=\sqrt Q$
makes the two sums identical, since the root number is one
\cite[Lecture~1, Theorem~1.1]{Roh}. We need positivity as $Q$
varies over products $qr$.
Scalar positivity of $V$ alone does not imply the matrix inequality
needed in \eqref{eq:gram}. The Gaussian in \eqref{eq:convol} supplies
the additional factor.

\begin{lemma}\label{lem:gauss}
For positive real numbers $q,r$ write
\begin{equation}\label{eq:B}
 B_{qr}=\exp\left(-\frac{(\log q-\log r)^2}{16}\right).
\end{equation}
On any finite set of such numbers, both $(B_{qr})$ and
$\bigl(B_{qr}V(y/\sqrt{qr})\bigr)$ are positive semidefinite for every
$y>0$. Moreover, $B_{qr}\asymp1$ for $X/2<q,r<X$.
\end{lemma}

\begin{proof}
Put $t=\log y$ and $l_q=\log q$. Completing the square gives
\[
 \frac14\left(t-u-\frac{l_q+l_r}{2}\right)^2
   +\frac{(l_q-l_r)^2}{16}
 =\frac{(t-u-l_q)^2}{8}+\frac{(t-u-l_r)^2}{8}.
\]
It follows from \eqref{eq:convol} that
\begin{equation}\label{eq:gauss}
 \begingroup\color{PaperMath}
 B_{qr}V(y/\sqrt{qr})=
 \int_{\R}\ee^{-(t-u-l_q)^2/8}\ee^{-(t-u-l_r)^2/8}
                   \frac{A_0(u)}{\sqrt{4\pi}}\dd u .
 \endgroup
\end{equation}
Write $\dd\mu(u)=A_0(u)\dd u/\sqrt{4\pi}$ and
$h_{q,y}(u)=\exp(-(\log y-u-l_q)^2/8)$. Although $\mu$ has infinite
mass, $\int_{\R}h_{q,y}^2\dd\mu=V(y/q)\le1$.
Thus \eqref{eq:gauss} is a Gram representation in $L^2(\mu)$.
Letting $y\downarrow0$ in each finite quadratic form gives the
assertion for $B$ by \eqref{eq:Vest}. On the specified interval
$|\log(q/r)|\le\log2$.
\end{proof}

\section{A bilinear estimate for root numbers}\label{sec:roots}

Throughout this section $g\ge3$. Put $K=\Q(\zeta_g)$ for a fixed
primitive $g$th root of unity $\zeta_g$, let $\Ocal$ be its ring of
integers, and let $d=[K:\Q]=\varphi(g)$. We write $\N$ for the
absolute ideal norm. All ideals in sums are nonzero integral ideals.
Each $q\in\Primes$ splits completely in $K$. Choose one prime ideal
$\fq$ above each $q$ and set
\begin{equation}\label{eq:choice}
 \psi_q(n)=\psym n{\fq}.
\end{equation}
For a prime ideal $\fp\nmid g$ and $\alpha\notin\fp$, the symbol
$\psym{\alpha}{\fp}$ is the element of $\mu_g$ congruent to
$\alpha^{(\N\fp-1)/g}$ modulo $\fp$. We extend the symbol
multiplicatively in the denominator and by zero on noncoprime
arguments. As $\Ocal/\fq=\mathbb F_q$, the character in
\eqref{eq:choice} has exact order $g$. It is even since $2g\mid q-1$.
For $q\ne r$ write $\ch=\psi_q\overline{\psi_r}$.

\begin{proposition}\label{prop:bilinear}
For any coefficients $|a_q|,|b_r|\le1$ and any $\eps>0$,
\begin{equation}\label{eq:bilinear}
 \begingroup\color{PaperMath}
 \left|\sum_{\substack{q,r\in\Primes\\q\ne r}}
          a_q b_r\,\omega(\ch)\right|
 \ll_{g,\eps} X^{2-1/(2d)+\eps}.
 \endgroup
\end{equation}
The estimate is uniform in the choice of the prime ideals above the
members of $\Primes$.
\end{proposition}

\subsection{The character attached to a row}
For $q\ne r$, the Chinese remainder formula for Gauss sums gives
\begin{equation}\label{eq:root}
 \omega(\ch)=\xi_q\overline{\xi_r}\,
       \psi_q(r)\overline{\psi_r(q)},\qquad
 \xi_q=\frac{\tau(\psi_q)}{\sqrt q}.
\end{equation}
Indeed, writing a residue modulo $qr$ as $ur+vq$ gives the local
character factors $\psi_q(u)\psi_q(r)$ and
$\overline{\psi_r(v)}\,\overline{\psi_r(q)}$ and additive factors
$\ee^{2\pi i u/q}$ and $\ee^{2\pi i v/r}$. Evenness gives
$\tau(\overline{\psi_r})=\overline{\tau(\psi_r)}$.
For an ideal $\fb$ coprime to $(gq)$ define
\begin{equation}\label{eq:R}
 R_q(\fb)=\psi_q(\N\fb)\,\overline{\psym q{\fb}},
\end{equation}
and put $R_q(\fb)=0$ otherwise. In particular, if $\fr$ is the chosen
prime above $r$, then $R_q(\fr)=\psi_q(r)\overline{\psi_r(q)}$
for $q\ne r$ and $R_q(\fq)=0$. On the group of fractional ideals
coprime to $(gq)$ we extend the nonzero values by multiplicativity.

For $t\in(\Z/g\Z)^\times$, let $\sigma_t(\zeta_g)=\zeta_g^t$ and
$\fq_t=\sigma_t\fq$. In particular $\fq_1=\fq$. For a second prime
$q'$ we use the notation $\fq'_t$.

\begin{lemma}\label{lem:conduct}
The restriction of $R_q$ to ideals prime to $(gq)$ is a ray class
character modulo $(g^3q)$. If $q\ne q'$, the primitive character
inducing $R_q\overline{R_{q'}}$ is nonprincipal. Its conductor $\ff$
satisfies, for some ideal $\ff_g$ supported above $g$,
\begin{equation}\label{eq:conduct}
 \ff=\ff_g\prod_{t\ne1}\fq_t\fq'_t,
 \qquad \ff_g\mid(g^3),\qquad \N\ff\ll_g X^{2(d-1)} .
\end{equation}
\end{lemma}

\begin{proof}
Suppose first that $\alpha\in\Ocal$ is coprime to $(gq)$ and
$\alpha\equiv1\bmod g^3\Ocal$. At each finite place $v\mid g$,
$v(\alpha-1)>2v(g)$. Hensel's lemma, applied to $T^g-\alpha$ at $1$,
shows that $\alpha$ is a $g$th power in $K_v$. All archimedean places
are complex. Since $K$ contains $\mu_g$ and $q,\alpha,g$ are pairwise
coprime in $\Ocal$, the power reciprocity law
\cite[Ch.~VI, Theorem~8.3]{Neu} expresses the quotient of the two
symbols below as a product of Hilbert symbols at $v\mid g\infty$.
Each local symbol is $1$ by the preceding observations, so
\begin{equation}\label{eq:recip}
 \psym q{(\alpha)}=\psym{\alpha}{(q)}.
\end{equation}
As $K$ is totally imaginary, its field norm on $K^\times$ is positive.
Using $\N((\alpha))=\prod_t\sigma_t^{-1}\alpha$ and Galois equivariance,
we have
\[
 \psym{\sigma_t^{-1}\alpha}{\fq}
   =\sigma_t^{-1}\left(\psym{\alpha}{\fq_t}\right)
   =\psym{\alpha}{\fq_t}^{t^{-1}},
\]
where $t^{-1}$ denotes an inverse modulo $g$. In particular,
$\psi_q(\N((\alpha)))$ is the product of the symbols at $\fq_t$
with exponents $t^{-1}$. By \eqref{eq:recip} the conjugated factor in
\eqref{eq:R} subtracts one from each exponent, so
\begin{equation}\label{eq:principal}
 R_q((\alpha))=\prod_{t\in(\Z/g\Z)^\times}
                       \psym{\alpha}{\fq_t}^{t^{-1}-1}.
\end{equation}

Formula~\eqref{eq:principal} also holds for a fractional element $\alpha$
that is a unit at all primes above $gq$ and satisfies
$\alpha\equiv1\bmod^\times(g^3)$ in the local sense. To see this, choose
an integral denominator in the ideal $\{b\in\Ocal:b\alpha\in\Ocal\}$
that is congruent to $1$ modulo $(g^3q)$. Such a choice follows from the
Chinese remainder theorem because the denominator ideal is coprime to
$(gq)$. Apply \eqref{eq:principal} to the numerator and denominator
separately. In particular, $R_q$ is trivial on principal ideals with
generator congruent to $1$ modulo $(g^3q)$, proving the ray class
assertion.

Now set
\[
 \fm=(g^3qq'),\qquad
 \fm'=(g^3)\prod_{t\ne1}\fq_t\fq'_t=\fm/(\fq\fq').
\]
Since $q$ and $q'$ split completely, all the displayed primes over
them are distinct. The natural map
$\Cl_{\fm}(K)\to\Cl_{\fm'}(K)$ is surjective. Indeed, an ideal prime
to $\fm'$ can be multiplied by a principal fractional ideal $(b)$
with $b\equiv1\bmod^\times\fm'$ and with prescribed valuations at
$\fq,\fq'$ making the resulting ideal prime to $\fm$, by weak
approximation. The kernel consists of classes represented by
principal ideals $(\alpha)$ prime to $\fm$ with
$\alpha\equiv1\bmod^\times\fm'$. In \eqref{eq:principal} the exponent
for $t=1$ vanishes. All other factors are trivial on such $\alpha$,
both for $q$ and for $q'$. The quotient character therefore factors
through $\Cl_{\fm'}(K)$, so $\ff\mid\fm'$.

Conversely, fix any $t\ne1$. The local power residue character at
$\fq_t$ is surjective onto $\mu_g$ since its residue field is
$\mathbb F_q$ and $g\mid q-1$. Choose a unit residue whose symbol
is $\zeta_g$ at $\fq_t$, and the residue $1$ at all other prime
power factors of $\fm$. The Chinese remainder theorem supplies
$\alpha\in\Ocal$ with these residues. Then \eqref{eq:principal} gives
\[
 (R_q\overline{R_{q'}})((\alpha))
       =\zeta_g^{\,t^{-1}-1}\ne1 .
\]
This uses only $t^{-1}\not\equiv1\pmod g$, even if $g$ is composite.
If $\fq_t\nmid\ff$, then $\alpha\equiv1\bmod\ff$, a contradiction.
Interchanging $q$ and $q'$ also forces $\fq'_t\mid\ff$.
There exists such a $t$ since $g>2$, so the character is nonprincipal.
Each of these primes occurs to exponent one in $\fm'$. This proves
\eqref{eq:conduct}, with $\N\ff=(\N\ff_g)(qq')^{d-1}$.
\end{proof}

\subsection{Completion of a sum over ideals}
Fix a nonnegative $J\in C_c^\infty((0,\infty))$ equal to $1$ on
$[2^{-d},1]$. Let $\widehat J(s)=\int_0^\infty J(u)u^s\dd u/u$.

\begin{lemma}\label{lem:completion}
If $q\ne q'$ then, for every $\eps>0$,
\begin{equation}\label{eq:completion}
 \sum_{\fb}J(\N\fb/X^d) R_q(\fb)\overline{R_{q'}(\fb)}
       \ll_{g,J,\eps} X^{d-1+\eps}.
\end{equation}
\end{lemma}

\begin{proof}
Let $\rho$ be the primitive character of conductor $\ff$ in
Lemma~\ref{lem:conduct}. The original series omits all primes above
$gqq'$, including those removed in passing to the primitive conductor.
Mellin inversion expresses the left side of \eqref{eq:completion} as
\begin{equation}\label{eq:mellin}
 \frac1{2\pi i}\int_{(2)}
   \widehat J(s)X^{ds}L_K(s,\rho)E(s)\dd s,\qquad
 E(s)=\prod_{\substack{\fp\mid(gqq')\\\fp\nmid\ff}}
       \left(1-\rho(\fp)(\N\fp)^{-s}\right).
\end{equation}
This distinction between the conductor and the omitted primes is
needed at the chosen primes $\fq,\fq'$.

For clarity, up to a factor independent of $s$, the completion of
$L_K(s,\rho)$ is
\[
 (|D_K|\N\ff)^{s/2}
       \bigl((2\pi)^{-s}\Gamma(s)\bigr)^{d/2}L_K(s,\rho),
\]
where $D_K$ is the discriminant of $K$. Here $\rho$ has finite
order, $K$ has $d/2$ complex places and $\ff\ne(1)$ by
Lemma~\ref{lem:conduct}, since $d\ge2$. The completion is entire and
satisfies a functional equation relating $s$ to $1-s$ and $\rho$
to $\overline\rho$, with a factor of modulus one
\cite[Ch.~VII, Theorem~8.5 and Corollary~8.6]{Neu}.
On $\Real s=-\delta$, $0<\delta<1/4$, absolute convergence on the
reflected line and Stirling's formula give
\[
 |L_K(-\delta+it,\rho)|
 \ll_{g,\delta}(\N\ff)^{1/2+\delta}
                (1+|t|)^{d(1/2+\delta)}.
\]
For the shift itself, the convexity estimate of
\cite[Lemma~2.1]{Zam} gives, for $-\delta\le\sigma\le1+\delta$,
\[
 |L_K(\sigma+it,\rho)|
 \ll_{g,\delta}
 \bigl(\N\ff\,(1+|t|)^d\bigr)^{(1-\sigma+\delta)/2}.
\]
Here $\rho$ is primitive and nonprincipal, and $K$ is fixed.
Absolute convergence covers $1+\delta\le\sigma\le2$.
The finite product $E(s)$ is bounded for fixed $q,q'$ throughout
this strip. The rapid decay of $\widehat J$ makes the horizontal
integrals tend to zero, and there is no residue.

By \eqref{eq:conduct}, the only factors of $E(s)$ outside $g$
are those at $\fq,\fq'$, of norms $q,q'$. In particular
$|E(-\delta+it)|\ll_g X^{2\delta}$ uniformly in $t,q,q'$.
The shifted integral is therefore
\[
 \ll_{g,J,\delta}
 X^{-d\delta}X^{(d-1)(1+2\delta)}X^{2\delta}
       =X^{d-1+d\delta}.
\]
Taking $0<\delta<\min(1/4,\eps/d)$ proves the lemma.
\end{proof}

\subsection{Amplification}
Friedlander, Iwaniec, Mazur and Rubin \cite[\S7]{FIMR} use high
powers to lengthen one variable in a bilinear form over ideals.
Their setting is totally real. Here we give the argument over $K$
with exponent $d$, so the ideal products have the length $X^d$
required in Lemma~\ref{lem:completion}.

\begin{proof}[Proof of Proposition~\ref{prop:bilinear}]
Absorb the phases in \eqref{eq:root} into the two coefficient sequences.
Since $R_q(\fq)=0$, it suffices to estimate $\sum_q |U_q|$, where
\[
 U_q=\sum_{r\in\Primes} b_r R_q(\fr).
\]
Choose $e_q$ with $|e_q|\le1$ and $e_q U_q^d=|U_q|^d$. By
multiplicativity,
\[
 \sum_q |U_q|^d=\sum_{\fb} a(\fb)\sum_q e_q R_q(\fb),\qquad
 a(\fb)=\sum_{\fr_1\cdots\fr_d=\fb} b_{r_1}\cdots b_{r_d}.
\]
Each $\fr_j$ is the chosen prime above $r_j\in\Primes$. Unique
factorization of ideals gives at most $d!$ ordered representations
of each product, even when some of the primes coincide. Thus
$\sum_\fb |a(\fb)|^2\le d!|\Primes|^d$. On the support of $a$ we
have $J(\N\fb/X^d)=1$, so Cauchy--Schwarz yields
\begin{equation}\label{eq:amplify}
 \left(\sum_q|U_q|^d\right)^2
   \ll_g X^d\sum_\fb J(\N\fb/X^d)
                      \left|\sum_q e_q R_q(\fb)\right|^2.
\end{equation}
Write $M=|\Primes|$. In the expansion of the sum over ideals in
\eqref{eq:amplify}, the equal row indices contribute $O_g(MX^d)$
since a fixed number field has $O_K(T)$ integral ideals of norm at
most $T$. For each distinct pair, Lemma~\ref{lem:completion} applies
with a coefficient $e_q\overline{e_{q'}}$ of modulus at most one. Thus
\[
 \left(\sum_q |U_q|^d\right)^2
 \ll_{g,\eps} X^d\bigl(MX^d+M^2X^{d-1+\eps}\bigr)
 \ll_{g,\eps} X^{2d+1+\eps}.
\]
H\"older's inequality now gives
\[
 \sum_q |U_q|\le M^{1-1/d}
                    \left(\sum_q |U_q|^d\right)^{1/d}
        \ll_{g,\eps} X^{2-1/(2d)+\eps/(2d)}.
\]
This proves \eqref{eq:bilinear}.
\end{proof}

\section{The weighted first moment}\label{sec:proof}

For Theorem~\ref{thm:main}, take $\theta=2b_g$ and $\eta=0$.
For Theorem~\ref{thm:transfer}, take $g\ge3$, $\theta=\delta/2$
and $0\le\eta<1$. In either case fix $0<\alpha<\beta<\theta/2$
and take $\I$, $\Freq$, $W$, $F$ and $\lambda$ as in
Sections~\ref{sec:weights} and~\ref{sec:entropy}.
Let $M=|\Primes|$. By the prime number theorem for arithmetic
progressions,
\begin{equation}\label{eq:M}
 M\sim \frac{X}{2\varphi(2g)\log X}=x^{1/2+o(1)}.
\end{equation}
When $g=2$ use $\psi_q(n)=(\frac{n}{q})$, and when $g\ge3$ use
\eqref{eq:choice}. In either case the characters are even and have
order $g$. Define $\ch(n)=\psi_q(n)\overline{\psi_r(n)}$ for all pairs.
For $q\ne r$ both local components are nonprincipal and primitive.
By the Chinese remainder theorem the conductor is $qr$ and the
order is the least common multiple of the local orders, hence $g$.
On $q=r$ the coefficients $|\psi_q(n)|^2$ are auxiliary. We use
them only in sums and matrices, never in the functional equation.

For large $x$ all $p\in\I$ are smaller than $X/2$. We may therefore set
\[
 z_q=(\psi_q(p))_{p\in\I}\in\widehat\G,\qquad
 W_{qr}=W(z_q\overline{z_r}).
\]
Choose $B_{qr}$, $N_{qr}$ and $h_g$ by
\begin{equation}\label{eq:choiceN}
 \begin{array}{c|c|c|c}
    & B_{qr}&N_{qr}&h_g\\ \hline
   g=2 & \exp(-(\log(q/r))^2/16)&\sqrt{qr}&2\\
   g\ge3 &1& x^{1-\theta}&1
 \end{array}
\end{equation}
so that $N_{qr}\asymp x^{1-\theta}$ in either case. For $g=2$
and $q\ne r$, the character $\ch$ equals $\chi_{qr}$ in the
Kronecker notation for positive fundamental discriminants. In this
case the quadratic Gauss sum formula and quadratic reciprocity give
\[
 \omega(\ch)=\frac{\tau(\psi_q)}{\sqrt q}
             \frac{\tau(\psi_r)}{\sqrt r}
             \left(\frac rq\right)\left(\frac qr\right)=1,
\]
since $q\equiv r\equiv1\pmod4$ (see \cite[Lecture~1, Theorem~1.1]{Roh}).
The two sums of \eqref{eq:afe} agree for $N_{qr}=\sqrt{qr}$, which
accounts for $h_g=2$. We never apply \eqref{eq:afe} to $q=r$.

Define the total weights
\[
 \Tr=\sum_{q,r}B_{qr}W_{qr},\qquad
 \Tr_*=\sum_{q\ne r}B_{qr}W_{qr}.
\]
All the summands are real and nonnegative. The matrix $B$ is positive
semidefinite, by Lemma~\ref{lem:gauss} for $g=2$ and directly for
$g\ge3$. Taking $u_q=1$ in \eqref{eq:gram} and then using
\eqref{eq:W}, we obtain
\begin{equation}\label{eq:T}
 \Tr\ge\sum_{q,r}B_{qr}\gg M^2,\qquad
 0\le\Tr-\Tr_*=MW(1)\le Mx^\beta=o(\Tr).
\end{equation}

\begin{proposition}\label{prop:moment}
With the parameters of Theorem~\ref{thm:main}, or those of
Theorem~\ref{thm:transfer} under $\ZFR_K(\delta)$, we have
\begin{equation}\label{eq:moment}
 \begingroup\color{PaperMath}
 \frac1{\Tr_*}\sum_{q\ne r} B_{qr}W_{qr}\Real L(\half,\ch)
            \ge h_g\lambda-o(1).
 \endgroup
\end{equation}
\end{proposition}

\subsection{The first sum}
Write
\[
 A_{qr}=\sum_{n\ge1}\frac{\ch(n)}{\sqrt n}V(n/N_{qr}).
\]
We first sum over all pairs. For each fixed $n$ the matrix
$\bigl(B_{qr}V(n/N_{qr})\bigr)$ is positive semidefinite. In the
quadratic case this follows from \eqref{eq:gauss}. For higher orders,
the entries are all the same nonnegative number. Lemma~\ref{lem:gram}
with $u_q=\psi_q(n)$ now implies
\begin{equation}\label{eq:npositive}
 \sum_{q,r}B_{qr}W_{qr}\ch(n)V(n/N_{qr})\ge0 .
\end{equation}
In particular this sum is real, even for complex characters.
For $g=2$ the positivity can be seen directly. With $h_{q,n}$ and
$\mu$ from Lemma~\ref{lem:gauss}, the left side of \eqref{eq:npositive}
equals
\[
 \sum_{v\in\G}\widehat W(v)\int_{\R}
     \left|\sum_q z_q^v\psi_q(n) h_{q,n}(u)\right|^2\dd\mu(u).
\]
This identity uses the full array, including $q=r$. No positivity is
required of the sum restricted to distinct pairs.

Let $\D$ consist of all squarefree products of primes in $\I$, including
$1$. By absolute convergence and \eqref{eq:npositive}, discarding the
integers outside $\D$ can only decrease the full weighted sum. For each
pair, \eqref{eq:Vest} gives
\begin{align}
 \sum_{n\in\D}\frac{|V(n/N_{qr})-1|}{\sqrt n}
 &\ll N_{qr}^{-1/4}\sum_{n\in\D} n^{-1/4}\notag\\
 &= N_{qr}^{-1/4}\prod_{p\in\I}(1+p^{-1/4})
 \le x^{-1/8+o(1)}. \label{eq:replace}
\end{align}
Indeed, $N_{qr}\gg x^{1/2}$, and the logarithm of the product is
$O(Y^{3/4})=o(\log x)$. The estimate for $|V-1|$ holds even for terms
with $n>N_{qr}$. Thus the aggregate cost is $O(\Tr x^{-1/8+o(1)})$.
Since
\[
 \Real\sum_{n\in\D}\frac{\ch(n)}{\sqrt n}=F(z_q\overline{z_r}),
\]
we can apply \eqref{eq:boost} to obtain
\begin{align*}
 \sum_{q,r}B_{qr}W_{qr}\Real A_{qr}
 &\ge\sum_{q,r}B_{qr}W_{qr}F(z_q\overline{z_r})
                       -O(\Tr x^{-1/8+o(1)})\\
 &\ge(\lambda-o(1))\Tr .
\end{align*}
We must subtract the entire auxiliary diagonal from this estimate.
By \eqref{eq:Vsum}, \eqref{eq:M} and \eqref{eq:T}, its contribution,
divided by $\Tr$, is at most
\begin{equation}\label{eq:diagonal}
 \frac{W(1)}{\Tr}\sum_q |A_{qq}|
 \ll\frac{Mx^\beta x^{(1-\theta)/2}}{\Tr}
 \le x^{\beta-\theta/2+o(1)}=o(1).
\end{equation}
Here $\beta<\theta/2$. In particular, for $g=2$ we have
$N_{qq}=q$ and $|A_{qq}|\ll\sqrt q$, so the normalized cost is
$O(x^{\beta-1/4}\log x)$. It follows that
\begin{equation}\label{eq:first}
 \sum_{q\ne r}B_{qr}W_{qr}\Real A_{qr}
      \ge(\lambda-o(1))\Tr .
\end{equation}
For $g=2$, equation~\eqref{eq:first} already proves
Proposition~\ref{prop:moment}, since $\Tr\ge\Tr_*$ and the lower bound
is positive for large $x$.

\subsection{The dual sum for higher orders}
For $g\ge3$ we have $B_{qr}=1$ and $N=x^{1-\theta}$. Put
\[
 \mathcal U=\sum_{q\ne r}W_{qr}\omega(\ch)
       \sum_{n\ge1}\frac{\overline{\ch(n)}}{\sqrt n}
                     V\!\left(\frac{nN}{qr}\right).
\]
We estimate this sum first for Theorem~\ref{thm:main}, with
$d=\varphi(g)$ and $\theta=1/(4d)$. Take $\sigma_0=1/2+\sigma_1$ with $0<\sigma_1<1/2$. We can move the
line in the definition of $V$ from $2$ to $\sigma_0$ without crossing
a pole. On the new line the Dirichlet series converges absolutely.
Expanding $W$ and interchanging sums and the integral gives
\begin{equation}\label{eq:dualint}
 \mathcal U=\frac{1}{2\pi i}\int_{(\sigma_0)}
   \gamma(s)\ee^{s^2}\left(\frac{x}{N}\right)^s
   \sum_{n\ge1}\frac{1}{n^{1/2+s}}\!
   \sum_{v\in\G}\widehat W(v)\,\mathcal B(v,n,s)\frac{\dd s}{s},
\end{equation}
where
\[
 \mathcal B(v,n,s)=\sum_{q\ne r}\omega(\ch)
   \left[(q/X)^s z_q^v\overline{\psi_q(n)}\right]
   \left[(r/X)^s \overline{z_r^v}\psi_r(n)\right].
\]
Each bracket has modulus at most $1$ since $q,r<X$ and
$\Real s>0$. The bound in Proposition~\ref{prop:bilinear} applies
uniformly in $v,n$ and $\operatorname{Im}s$. The absolute sum of the
Fourier coefficients is at most $x^\beta$ by \eqref{eq:W}.
Using $\sum_n n^{-1-\sigma_1}<\infty$ and the Gaussian decay in
\eqref{eq:dualint}, we get
\begin{align}
 \frac{|\mathcal U|}{\Tr}
 &\ll_{g,\sigma_1,\eps}
 \frac{x^\beta X^{2-1/(2d)+\eps}}{\Tr}
       \left(\frac{x}{N}\right)^{1/2+\sigma_1}\notag\\
 &\le x^{\beta-\theta/2+\theta\sigma_1+\eps/2+o(1)}=o(1).
 \label{eq:dualbound}
\end{align}
Indeed, $X^{-1/(2d)}=x^{-\theta}$. With
$h=\theta/2-\beta>0$, choose $\sigma_1=h/(4\theta)$ and $\eps=h/2$.
The last exponent of $x$ is then $-h/2+o(1)$ for these fixed parameters.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:moment}]
When $g\ge3$, we have $\mathcal U=o(\Tr)$ by \eqref{eq:dualbound}
for the first choice of parameters and by Proposition~\ref{prop:dualz}
in Section~\ref{sec:transfer} for the second. Insert these estimates
and \eqref{eq:first} into \eqref{eq:afe} for the distinct pairs. The numerator of
\eqref{eq:moment} is at least $(\lambda-o(1))\Tr$. This suffices
because $\Tr\ge\Tr_*$ and $\lambda\to\infty$. The quadratic case was
settled following \eqref{eq:first}.
\end{proof}

\subsection{Counting distinct conductors}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $\eta=0$, fix $0<c<c_g$ and choose
\begin{equation}\label{eq:params}
     \frac{c^2}{\kappa_g^2}<\alpha<\beta<b_g .
\end{equation}
Put $H_x=\exp(c\Phi(x))$. Propositions~\ref{prop:weight}
and~\ref{prop:moment} show that the weighted average in
\eqref{eq:moment} exceeds $2H_x$ for all sufficiently large $x$.
Let $J_x$ be the number of ordered pairs $q\ne r$ with
$\Real L(1/2,\ch)\ge H_x$. Every weight $B_{qr}W_{qr}$ is nonnegative
and at most $x^\beta$. By \eqref{eq:Vsum} each central value has
absolute value $O(x^{1/4})$. Splitting the sum at $H_x$ therefore gives
\[
 2H_x\Tr_*\le H_x\Tr_*+O(J_x x^{\beta+1/4}).
\]
By \eqref{eq:T} and \eqref{eq:M},
\[
 \mathcal N_g(x;c)\ge \frac{J_x}{2}
      \gg_g \frac{H_x x^{3/4-\beta}}{(\log x)^2}.
\]
Each unordered pair gives one conductor by unique factorization.
The two orderings give conjugate characters with the same real part.
Other characters of the same conductor may also qualify, so the
count with our chosen characters is a lower bound. Taking a lower
limit and then letting $\beta$ decrease to $c^2/\kappa_g^2$ proves
\eqref{eq:count}.

For the simultaneous assertion \eqref{eq:central}, choose a sequence
$c_j\uparrow c_g$ and, for each $j$, a pair $\alpha_j,\beta_j$
satisfying \eqref{eq:params} with $c=c_j$. Since $\beta_j<b_g$, we can
choose increasing thresholds $x_j\to\infty$ such that
$\mathcal N_g(x;c_j)\ge x^{3/4-b_g}$ for all $x\ge x_j$.
On $[x_j,x_{j+1})$ use the threshold $c_j\Phi(x)$ for the logarithm.
This yields a single error term tending to zero for all the conductors
counted. In particular, no uniformity of \eqref{eq:dualbound} as
$\beta\uparrow b_g$ is needed. Finally, \eqref{eq:const} gives the stated values of $c_g$.
\end{proof}

\begin{remark}
The two estimates \eqref{eq:diagonal} and \eqref{eq:dualbound}
explain the dependence on the order. In the higher-order case, if a
bound $X^{2-\Delta+\eps}$ is available in \eqref{eq:bilinear} for
some $0<\Delta\le1$, then choosing $\theta=\Delta/2$ allows any
$\beta<\Delta/4$. The same proof gives a leading coefficient
$\sqrt{\Delta/2}$ for $g\ge3$. The quadratic argument uses the sign of
the root number. Section~\ref{sec:transfer} uses the distribution of
the singular values to estimate the weighted dual sum directly.
\end{remark}

\section{A uniform coefficient from a zero-free half-plane}\label{sec:transfer}
Let $g\ge3$, $K=\Q(\zeta_g)$, $d=\varphi(g)$, and assume $\ZFR_K(\delta)$.
We retain the notation of Sections~\ref{sec:roots} and~\ref{sec:proof}.
In particular, $M=|\Primes|$ and the prime ideal above each member of
$\Primes$ is arbitrary. For a matrix $A$ write $\snorm{A}{p}$ for
the $\ell^p$ norm of its singular values. We first estimate the root
number matrix, then the matrix paired with it in the dual sum.

\subsection{Prime ideal sums}
Fix a smooth nonnegative function $w$ supported in $(1/3,2)$ and
at least $1$ on $[1/2,1]$. Put
$w_\fp=w(\N\fp/X)\log(\N\fp)/\log(X/2)$ for prime ideals of $K$.
In particular $w_\fq\ge1$ for each chosen prime.

\begin{lemma}\label{lem:prime}
Let $B>0$ be fixed. If $\rho$ is a nonprincipal finite-order Hecke
character modulo $\fm$ with $\log\N\fm\le(\log x)^B$, then
\[
 \sum_{\fp}w_\fp\rho(\fp)\ll_{g,B,w,\delta,\eps} X^{1-\delta+\eps}.
\]
\end{lemma}
\begin{proof}
Write $\rho^*$ for the primitive character inducing $\rho$ and
$\ff$ for its conductor. The omitted primes divide $\fm$, so replacing
$\rho$ by $\rho^*$ changes the sum by $O_w(\log(2\N\fm))$.
In this proof write $L_K(s)=L_K(s,\rho^*)$.
Fix $0<\epsilon<\min(\delta/2,\eps/2)$. For
$1-\delta+\epsilon\le\sigma\le2$ we claim that
\[
 \left|\frac{L'_K}{L_K}(\sigma+it)\right|
 \ll_{g,\delta,\epsilon} \log\big(2\N\ff\,(3+|t|)^d\big).
\]
The closed disk of radius $1+\delta-\epsilon/4$ about $2+it$
lies in the zero-free half-plane. Take the branch of $\log L_K$
given at the centre by the absolutely convergent Euler product,
so that $|\log L_K(2+it)|\ll_g1$. For $\Real s\le 5/4$ in this
disk use \cite[Lemma~2.1]{Zam} with its strip parameter $1/4$,
and use absolute convergence farther right. These bounds give the
claimed logarithmic order as an upper bound for $\Real\log L_K$.
Borel--Carath\'eodory bounds $|\log L_K|$ on the concentric disk
of radius $1+\delta-\epsilon/2$. Cauchy's estimate on circles of
radius $\epsilon/4$ about $\sigma+it$ proves the claim.

Write $\widehat w(s)=\int_0^\infty w(u)u^s\dd u/u$.
The Mellin transform decreases rapidly on fixed vertical strips,
so a contour shift without residues gives
\begin{align*}
 \sum_{\fp}\sum_{j\ge1}(\log\N\fp)\rho^*(\fp)^j
                     w((\N\fp)^j/X)
 &=\frac1{2\pi i}\int_{(1-\delta+\epsilon)}
     -\frac{L'_K}{L_K}(s)\widehat w(s)X^s\dd s\\
 &\ll_{g,w,\delta,\epsilon} X^{1-\delta+\epsilon}\log(2\N\ff).
\end{align*}
For $j\ge2$ the underlying rational primes are at most $\sqrt{2X}$
and each has at most $d$ prime ideals above it. These powers cost
$O_{g,w}(\sqrt X\log^2 X)$. Divide by $\log(X/2)$ and use
$\delta\le1/2$ and $\log(2\N\ff)\ll(\log x)^B$ to conclude.
\end{proof}

\subsection{Kummer characters for general exponents}\label{sec:kummer}
For a positive integer $A$, put $\rho_A(\fp)=\psym A{\fp}$ for
$\fp\nmid(gA)$ and extend multiplicatively, omitting primes over $gA$.
We need a conductor bound even when the degree of the radical
extension is a proper divisor of $g$.

\begin{lemma}\label{lem:kummer}
If $A\notin K^{\times g}$, the symbol $\rho_A$ is a nonprincipal
ray class character modulo $\fm_A=(g^g A^{g-1})$. Its order is
$[K(A^{1/g}):K]$, a divisor of $g$ greater than one.
\end{lemma}
\begin{proof}
Put $b=A^{1/g}>0$ and $E=K(b)$. Since $\mu_g\subset K$,
$E$ is the splitting field of $t^g-A$. The map
$\sigma\mapsto\sigma(b)/b$ embeds $\operatorname{Gal}(E/K)$
into $\mu_g$. It is a nontrivial character of this cyclic group
because $b\notin K$. By Artin reciprocity it gives a Hecke character
of the same order \cite[Ch.~VII, discussion preceding (10.6)]{Neu}.

Let $P$ be the minimal polynomial of $b$ over $K$.
Since $b$ is integral, $t^g-A=PR$ with $P,R$ monic in $\Ocal[t]$.
Writing $\ff_A$ for the conductor of the character just constructed,
we have the following ideal divisibilities in $\Ocal$.
\[
 \ff_A\mid \mathfrak d_{E/K}\mid
  (\operatorname{disc}P)\mid
  (\operatorname{disc}(t^g-A))=(g^g A^{g-1}).
\]
The first step uses the conductor--discriminant formula and the
identification of one-dimensional conductors
\cite[Ch.~VII, (11.9)--(11.10)]{Neu}. For the second, localize at
each prime of $\Ocal$. The discriminant of the power basis of
$\Ocal[b]$ is the field discriminant times the square of the
local index. The third follows from
$\operatorname{disc}(PR)=\operatorname{disc}(P)
 \operatorname{disc}(R)\operatorname{Res}(P,R)^2$ if $R\ne1$,
and is immediate if $R=1$.

Thus $\fp\nmid(gA)$ is unramified in $E$. Modulo a prime above $\fp$,
arithmetic Frobenius satisfies
\[
 \frac{\operatorname{Frob}_\fp(b)}{b}
 \equiv b^{\N\fp-1}=A^{(\N\fp-1)/g}.
\]
Reduction is injective on $\mu_g$ at such primes, so the character
has exactly the stated values $\rho_A(\fp)$. Enlarging its modulus
to $\fm_A$ omits the required primes and preserves its order, by
surjectivity of the map of ray class groups as in
Lemma~\ref{lem:conduct}.
\end{proof}

In particular, $\log\N\fm_A=d(g\log g+(g-1)\log A)$.
The bound of Lemma~\ref{lem:prime} is therefore uniform in these
nonprincipal symbols whenever $\log A\le(\log x)^{O_g(1)}$.

\subsection{Fourth moment of the root number matrix}
Let $\Omega_{qr}=\omega(\ch)$ for $q\ne r$ and $\Omega_{qq}=0$.
By \eqref{eq:root} and \eqref{eq:R}, removing the unitary diagonal
factors leaves the matrix $(R_q(\fr))_{q,r}$. For $q\ne q'$,
Lemma~\ref{lem:conduct} gives a nonprincipal row quotient
$R_q\overline{R_{q'}}$ of modulus $(g^3qq')$. Its log norm is
$O_g(\log X)$, so Lemma~\ref{lem:prime} applies to this quotient.

\begin{proposition}\label{prop:omega}
Uniformly in the choices of prime ideals,
\[
 \begingroup\color{PaperMath}
 \snorm{\Omega}{4}\ll_{g,\eps}X^{1-\delta/2+\eps}.
 \endgroup
\]
\end{proposition}
\begin{proof}
Put $B=(R_q(\fr))_{q,r}$ and let $u_\fp=(R_q(\fp))_q$.
Adjoin all prime ideal columns in the support of $w$ by putting
$C_{q,\fp}=\sqrt{w_\fp}R_q(\fp)$. Then
\[
 CC^*-BB^*=\sum_\fp
 \big(w_\fp-\Ind_{\{\fp\text{ chosen}\}}\big)u_\fp u_\fp^*\succeq0.
\]
Every coefficient is nonnegative. Hence the ordered eigenvalues
of $BB^*$ are bounded by the corresponding eigenvalues of $CC^*$.
Since $\Omega$ and $B$ have the same singular values,
\[
 \snorm{\Omega}{4}^4
 \le\operatorname{tr}((CC^*)^2)
 =\sum_{q,q'}\left|\sum_\fp w_\fp R_q(\fp)
                  \overline{R_{q'}(\fp)}\right|^2
 \ll_{g,\eps} X^3+X^{4-2\delta+2\eps}.
\]
The diagonal uses $O_g(X)$ prime ideals and the other terms use
Lemma~\ref{lem:prime}. This suffices since $\delta\le1/2$.
\end{proof}

For instance, $\snorm{\Omega}{\infty}\le\snorm{\Omega}{4}$ gives
$\left|\sum a_q b_r\Omega_{qr}\right|\ll_{g,\eps}X^{2-\delta/2+\eps}$
for $|a_q|,|b_r|\le1$. Estimating the pairing with the whole
weighted short sum will make better use of the fourth norm.

\subsection{Mean square of the weighted short sum}\label{sec:short}
Let $\theta=\delta/2$ and fix $0<\alpha<\beta<\delta/4$.
Choose $\tau>0$ and set
\[
 h=\delta-2\beta-\theta-\tau>0,\qquad T=x^{\theta+\tau}.
\]
Such a choice exists since $\theta=\delta/2$ and $2\beta<\delta/2$.
Then $\theta+\tau<1/2$, so that $T<X/3$ for large $x$.
Use $W_{qr}$ from Section~\ref{sec:proof} with fixed $0\le\eta<1$.
For $\Real s\ge0$ write
\[
 H(s)_{qr}=W_{qr}\sum_{n\le T}\frac{\ch(n)}{n^{1/2+s}},
 \qquad \chi_{q,q}(n)=|\psi_q(n)|^2.
\]
The auxiliary diagonal of $H$ is retained.

Put $\mathcal J=\I\cup\{p\text{ prime}:p\le T\}$.
For $v\in(\Z/g\Z)^{\mathcal J}$ choose $0\le v_p<g$ and set
$A_v=\prod_{p\in\mathcal J}p^{v_p}$. Call $v$ exceptional when
$A_v\in K^{\times g}$. Write $\omega_0(g)$ for the number of
distinct rational primes dividing $g$.

\begin{lemma}\label{lem:exceptional}
If $g$ is odd, the only exceptional frequency is $0$.
If $g$ is even, the exceptional frequencies correspond exactly to
the squarefree divisors $b$ of $g$ supported on $\mathcal J$
such that $\sqrt b\in K$. The correspondence is $A_v=b^{g/2}$.
In particular there are at most $2^{\omega_0(g)}$ such frequencies.
\end{lemma}
\begin{proof}
Let $a=A_v^{1/g}>0$ for an exceptional $v$. Since $\mu_g\subset K$,
the positive root belongs to $K$. Complex conjugation is central in
the abelian group $\operatorname{Gal}(K/\Q)$, so each conjugate
$\sigma(a)$ is real. Consequently $\sigma(a)/a\in\mu_g\cap\R$.

For odd $g$ this ratio is always $1$, whence $a\in\Q$ and
$g\mid v_p$ for all $p$. This forces $v=0$, including when $g$
is odd and composite. For even $g$, the ratio is $\pm1$, so
$a^2\in\Q$. From $(a^2)^g=A_v^2$ we deduce $g\mid 2v_p$.
Thus $v_p\in\{0,g/2\}$ and $a^2=b=\prod_{v_p=g/2}p$.
If $p\nmid g$ then $p$ is unramified in $K$, and the valuation
of $A_v$ at every prime ideal above $p$ is $v_p$. Since $A_v=a^g$,
this forces $v_p=0$. Hence $b\mid g$. Conversely, any $b$ as in
the statement gives $b^{g/2}=(\sqrt b)^g\in K^{\times g}$.
\end{proof}

For instance, for $g=8$ we have $\sqrt2=\zeta_8+\zeta_8^{-1}$
for $\zeta_8=\exp(2\pi i/8)$, so $A_v=2^4$ gives a nonzero
exceptional frequency. Such a term cannot be estimated by
Lemma~\ref{lem:prime}.

\begin{proposition}\label{prop:H}
Uniformly for $\Real s\ge0$,
\[
 \begingroup\color{PaperMath}
 \snorm{H(s)}{1}\ll Mx^\beta\sqrt T,\qquad
 \snorm{H(s)}{2}\le M\exp(O_g(D_\eta)),\qquad
 \sum_{q,r} W_{qr}^2\le M^2\exp(O_g(D_\eta)).
 \endgroup
\]
\end{proposition}
\begin{proof}
The matrix $(W_{qr})$ is positive semidefinite by its Fourier
expansion. Its trace norm is its trace $MW(1)\le Mx^\beta$.
Each term of $H$ apart from the scalar coefficient is a unitary
diagonal conjugate of this matrix since $n\le T<X/3$.
The triangle inequality gives the first estimate.

For the second estimate, on $\mu_g^{\mathcal J}$ use the polynomial
$P_s(z)=\sum_{n\le T}z(n)n^{-1/2-s}$ where
$z(n)=\prod_{p\mid n}z_p^{\operatorname{ord}_p(n)}$.
Put $F_s(z)=W(z|_\I)^2|P_s(z)|^2$.
Since $\widehat W\ge0$ has sum $W(1)$, the convolution inequality
for the Fourier $\ell^1$ norm gives
\[
 \sum_v|\widehat F_s(v)|\le W(1)^2
       \left(\sum_{n\le T}n^{-1/2}\right)^2\ll x^{2\beta} T .
\]
Write $\sum_\fp'$ for a sum over degree-one prime ideals in the
support of $w_\fp$. Their residue characteristics exceed $X/3$,
so $z_\fp=((p/\fp)_g)_{p\in\mathcal J}$ lies in $\mu_g^{\mathcal J}$.
For each chosen pair, including the diagonal,
$|H(s)_{qr}|^2=F_s(z_\fq\overline{z_\fr})$. Since $F_s\ge0$
and the chosen primes have weights at least one, we can enlarge
the sum \emph{before} expanding in Fourier coefficients.
\begin{align}
 \snorm{H(s)}{2}^2
 &\le\sum_{\fp,\fr}'w_\fp w_\fr F_s(z_\fp\overline{z_\fr})
   =\sum_v\widehat F_s(v)\left|\sum_{\fp}'w_\fp z_\fp^v\right|^2 .
 \label{eq:enlarge}
\end{align}
The coefficients of $F_s$ need not be nonnegative. We bound
the terms on the right in absolute value. When
$\widehat F_s(v)\ne0$, the primes in the support of $v$ outside
$\I$ divide $nm$ for some $n,m\le T$, by expansion of $|P_s|^2$.
It follows that
\[
 \log A_v\le (g-1)\left(\sum_{p\in\I}\log p+2\log T\right)
              \ll_g(\log x)^{1+o(1)}.
\]
If $v$ is nonexceptional, then $z_\fp^v=\rho_{A_v}(\fp)$ for
all primes in the restricted sum. Lemma~\ref{lem:kummer} gives
a nonprincipal character with $\log\N\fm_{A_v}\le(\log x)^2$
for all sufficiently large $x$. Its order may be less than $g$,
which is why $\ZFR_K(\delta)$ covers all finite orders.
By Lemma~\ref{lem:prime}, after discarding $O_g(\sqrt X)$ ideals
of degree at least two, the prime sum is
$O_{g,\eps}(X^{1-\delta+\eps})$. Write $\mathcal E$ for the sum of
the absolute values of the nonexceptional terms in \eqref{eq:enlarge}.
By \eqref{eq:M} and $X=\sqrt x$ we obtain
\[
 \frac{\mathcal E}{M^2}\ll_{g,\eps} M^{-2}X^{2-2\delta+2\eps}x^{2\beta}T
 \ll_{g,\eps}(\log x)^2 x^{-h+\eps}=o(1)
 \qquad (0<\eps<h).
\]

For an exceptional frequency the prime sum is $O_g(M)$ by
\eqref{eq:M}, since there are at most $d$ primes over each
rational prime. Lemma~\ref{lem:exceptional} leaves only $O_g(1)$
such frequencies. For each, positivity in the original variables gives
\[
 |\widehat F_s(v)|\le\widehat F_s(0)=\E F_s
       \le(\E W^4\,\E|P_s|^4)^{1/2}.
\]
Here the expectation is over the full group $\mu_g^{\mathcal J}$.
It is important to distinguish its orthogonality relation from
the condition $A_v\in K^{\times g}$ in Lemma~\ref{lem:exceptional}.
Write $P_s(z)^2=\sum_{a\le T^2}c_a z(a)$, with
$|c_a|\le d_2(a)/\sqrt a$. The functions $d_j$ count ordered
factorizations into $j$ positive integers. Orthogonality over the
independent coordinates gives
\[
 \E z(a)\overline{z(a')}=\Ind_{\{a/a'\in\Q^{\times g}\}},
 \qquad
 \E|P_s|^4=\sum_{\substack{b\le T^2\\p^g\nmid b\ \forall p}}
       \left|\sum_{bu^g\le T^2}c_{bu^g}\right|^2,
\]
where $a,a'$ are supported on $\mathcal J$. Indeed their prime
exponents must agree modulo $g$ separately at every prime, including
those dividing $g$. Using $d_2(bu^g)\le d_2(b)d_2(u^g)$,
\[
 \E|P_s|^4\le
 \sum_{b\le T^2}\frac{d_2(b)^2}{b}
 \left(\sum_{u\ge1}\frac{d_2(u^g)}{u^{g/2}}\right)^2
 \ll_g (\log(2T))^4.
\]
Here $d_2(b)^2\le d_4(b)$ by comparison on prime powers, and
$\sum_{b\le T^2}d_4(b)/b\le(\sum_{n\le T^2}1/n)^4$.
The sum over $u$ converges since $d_2(u^g)\ll_{g,\eps}u^\eps$
and $g\ge3$. By Proposition~\ref{prop:weight} the exceptional
frequencies together cost $\ll_g M^2\exp(O_g(D_\eta))$.
This proves the second estimate. Taking $P_s=1$ throughout gives
the last one.
\end{proof}

\begin{corollary}\label{cor:pair}
Let $E_1,E_2$ be diagonal contractions, and let $\Real s\ge0$.
For some fixed $\gamma_0>0$,
\[
 \begingroup\color{PaperMath}
 \left|\operatorname{tr}(\Omega^*E_1H(s)E_2)\right|
        \ll M^2 x^{-\gamma_0}.
 \endgroup
\]
\end{corollary}
\begin{proof}
Set $A=E_1^*\Omega E_2^*$, so cyclicity of trace gives
$\operatorname{tr}(\Omega^*E_1H(s)E_2)=\operatorname{tr}(A^*H(s))$.
Multiplication on either side by a contraction cannot increase any
singular value, by the min--max principle. Write a singular value
decomposition $H(s)=\sum_j s_j u_jv_j^*$. By Cauchy--Schwarz,
\[
 \sum_j|u_j^*Av_j|^4
 \le\sum_j (v_j^*A^*Av_j)^2
 \le\sum_jv_j^*(A^*A)^2v_j
 \le\snorm{A}{4}^4\le\snorm{\Omega}{4}^4.
\]
Scalar H\"older followed by interpolation of $(s_j)$ now gives
\begin{align*}
 |\operatorname{tr}(A^*H(s))|
 &\le\snorm{\Omega}{4}\snorm{H(s)}{4/3}\\
 &\le\snorm{\Omega}{4}\snorm{H(s)}{1}^{1/2}\snorm{H(s)}{2}^{1/2}.
\end{align*}
Divide by $M^2$ and apply Propositions~\ref{prop:omega}
and~\ref{prop:H}. Since $D_\eta=o(\log x)$, the resulting bound is
\[
 X^{-\delta/2+o(1)}x^{\beta/2}T^{1/4}
     =x^{-h/4+o(1)}\ll x^{-\gamma_0},
 \qquad \gamma_0=h/8>0. \qedhere
\]
\end{proof}

\subsection{The dual sum and the conductor count}
\begin{proposition}\label{prop:dualz}
Under $\ZFR_K(\delta)$, with $\theta=\delta/2$ and the parameters
of Section~\ref{sec:short}, the dual sum $\mathcal U$ of
Section~\ref{sec:proof} satisfies $\mathcal U=o(\Tr)$.
\end{proposition}
\begin{proof}
Write
\[
 \overline{\mathcal U}=
 \sum_{q\ne r}\overline{\Omega_{qr}}W_{qr}
 \sum_{n\ge1}\frac{\ch(n)}{\sqrt n}
                  V\left(\frac{nN}{qr}\right).
\]
For any fixed $A>1/2$, uniformly over distinct pairs, \eqref{eq:Vest}
and $qr/N\le x^\theta$ give
\[
 \sum_{n>T} n^{-1/2}V(nN/(qr))
 \ll_A (qr/N)^A T^{1/2-A}\le\sqrt T\,x^{-A\tau}.
\]
Choose $A\tau>(\theta+\tau)/2$. The weighted tail is $o(\Tr)$
because $W_{qr}\ge0$ and $\sum_{q\ne r}W_{qr}\le\Tr$.
For the finite sum move the defining line of $V$ to $a=1/\log x>0$.
Let $E(s)=\operatorname{diag}((q/X)^s)$, a contraction for
$\Real s=a$. The truncated expression equals
\[
 \frac1{2\pi i}\int_{(a)}
 \gamma(s)\ee^{s^2}(x/N)^s
 \operatorname{tr}\bigl(\Omega^* E(s) H(s) E(s)\bigr)
 \frac{\dd s}{s}.
\]
Indeed $\operatorname{tr}(\Omega^*D)=
\sum_{q,r}\overline{\Omega_{qr}}D_{qr}$ for any matrix $D$.
The factor $(qr/x)^s$ splits into the two diagonal matrices with
the same exponent $s$, and $\Omega_{qq}=0$ removes the diagonal.
The scalar weight has absolute integral $O(1+\log\log x)$.
For $|\operatorname{Im}s|\le1$ this follows by integrating
$(a^2+t^2)^{-1/2}$, and for larger heights from the Gaussian decay.
Since $(x/N)^a=\ee^\theta$, Corollary~\ref{cor:pair} gives
$O(M^2x^{-\gamma_0}(1+\log\log x))=o(\Tr)$ by \eqref{eq:T}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
For \eqref{eq:transfer} take $\eta=0$ and
$c^2/2<\alpha<\beta<\delta/4$. The eigenvalue estimate
\eqref{eq:gain} gives $\lambda/\exp(c\Phi(x))\to\infty$.
Proposition~\ref{prop:dualz} supplies the dual estimate required
in Proposition~\ref{prop:moment}. The counting argument of
Section~\ref{sec:proof} gives
\[
 \mathcal N_g(x;c)\gg_g
 \exp(c\Phi(x))x^{3/4-\beta}/(\log x)^2 .
\]
Let $\beta$ decrease to $c^2/2$ after taking the lower limit.

For \eqref{eq:many} let $\delta=1/2$ and choose the specified
$\eta$ and $c^2/(2(1-\eta))<\alpha<\beta<1/8$.
Again $\lambda/H_x\to\infty$, where $H_x=\exp(c\Phi(x))$.
Let $\mathcal B$ be the ordered pairs of distinct primes with
$\Real L(1/2,\ch)\ge H_x$. The weighted average in \eqref{eq:moment}
exceeds $2H_x$ for large $x$. Subtracting the contribution of the
complement of $\mathcal B$ among distinct pairs gives
\[
 H_x M^2\ll H_x\Tr_*\le
            \sum_{(q,r)\in\mathcal B} W_{qr}|L(1/2,\ch)|.
\]
Under the Dirichlet hypothesis of Theorem~\ref{thm:transfer},
apply Chandee \cite[Corollary~1.2]{Cha} to the primitive even
character $\ch$ at $t=0$. The parameter in that corollary is
$\widetilde C=qr/2\asymp x$, so $\log\log\widetilde C\ge10$
for sufficiently large $x$. Thus
$|L(1/2,\ch)|\le\exp(O(L/\ell))$ uniformly in the pair.
Cauchy--Schwarz and Proposition~\ref{prop:H} now give
\[
 H_x M^2\ll
 \exp(O(L/\ell))|\mathcal B|^{1/2}
       \left(\sum_{q,r} W_{qr}^2\right)^{1/2}
 \le |\mathcal B|^{1/2}M\exp(O_g(D_\eta)).
\]
Since $L/\ell=o(D_\eta)$, $M\asymp_g\sqrt x/\log x$ and
$\mathcal N_g(x;c)\ge|\mathcal B|/2$, this proves \eqref{eq:many}.
\end{proof}

\end{document}